\documentclass[11pt,a4paper]{article}
\usepackage[margin=26mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,booktabs,longtable,array,calc,xcolor,hyperref}

\definecolor{nav}{RGB}{19,75,91}
\hypersetup{colorlinks=true,urlcolor=nav,linkcolor=black,citecolor=nav,pdfauthor={Jiarui Zhang},pdftitle={Analytic continuation across a regular bunching interface}}
\begin{document}
\begin{center}
{\small\sffamily\color{nav} PREPRINT\qquad JANUARY 2027\par}
\vspace{10pt}
{\LARGE\bfseries\color{nav} Analytic continuation across a regular\\[3pt]bunching interface\par}
\vspace{8pt}
{\large \href{https://orcid.org/0009-0007-3220-6520}{Jiarui Zhang}\par}
\end{center}
\begin{abstract}
We give a local analyticity criterion at the ends of a family of bunching segments in the planar quadratic monopolist problem. We assume a regular interface, the leaf moment equations, a real analytic fixed boundary and positive flux. A boundary determinant factors as the product of projected length and angular slope, up to a constant of modulus one. A holomorphic initial value problem then gives real analytic continuation in the quantity parameter.
\end{abstract}
\section{The interface and the hypotheses}
The issue here is continuation across the ends of a family of
line segments on which the gradient of a convex utility is constant.
One side of the interface consists of such segments and on the other
side the utility solves Poisson's equation. In the planar quadratic
monopolist problem these are the bunching and customization regions.
The interface with the zero-utility region is a different boundary.
For the geometric setup and the moment equations see McCann, Rankin
and Zhang \cite{MRZ}. Chen, Figalli and Zhang \cite{CFZ} establish
local $C^1$ regularity of the tamed interface. McCann, O'Brien and
Rankin \cite{MOR} study singularities and smooth portions. We assume
a regular arc and address its real analyticity under the following
explicit local hypotheses.

Use real coordinates $(y,x)$ and write $z=y+ix$. In an open interval
of real parameters $p$ consider segments from
$(\tau,b(\tau))$ to
\[
 Z(p)=\tau(p)+s(p)R(p)+i\big(b(\tau(p))+R(p)\big).
\]
Assume $b$ real analytic, $\tau,s,f,R$ continuously differentiable,
$R>0$, and the trace of $(v_y,v_x)$ along $Z$ equal to $(p,f(p))$.
Set
\[
 H=1-s b'(\tau)>0,\qquad
 W=(p-\tau)b'(\tau)+b(\tau)-f>0.
\]
Here $W$ is the outward boundary flux multiplied by the arclength
factor in these coordinates. Assume the moment equations
\begin{equation}\label{mom}
 2W\tau'=R^2s',\qquad 3H\tau'+2Rs'=1+s^2,\qquad f'=-s .
\end{equation}
These are the local leaf equations in the quantity parameter, compare
\cite[eqs.\ (57)--(58)]{MRZ}. On one side of the arc assume
$\Delta v=3$ with $v$ of class $C^2$ there and its gradient locally
Lipschitz up to the arc. Assume that the arc as a set is locally an
embedded $C^{1,\beta}$ curve for some $0<\beta<1$.

\medskip\noindent\textbf{Theorem.} Under these assumptions
$\tau,s,f,R$ and $Z$ are real analytic functions of $p$ on the
open parameter interval. The assertion is local and gives no
uniform radius at an endpoint where the flux or length tends to zero.

\section{The determinant}
Solving \eqref{mom}, put
\[
 T=\tau'=\frac{(1+s^2)R}{3HR+4W},\qquad
 K=s'=\frac{2W(1+s^2)}{R(3HR+4W)}.
\]
Both are positive. In particular
$\operatorname{Re} Z'-s\operatorname{Im} Z'=HT+RK>0$.
All rational expressions on the right extend holomorphically to a
complex neighborhood of each state $Y=(p,\tau,s,f,R)$, taking the
local power series of $b$.

On the Poisson side the function
\[
 G(z)=v_y-i v_x-\tfrac32\bar z+\tfrac32 z
\]
is holomorphic by the equation. On the arc it equals
$p-if+3i(b(\tau)+R)$. Along this arc differentiation gives
\[
 \binom{dZ}{dG}=
 \begin{pmatrix}
 T+KR+i b'T &s+i\\
 1+i s+3i b'T&3i
 \end{pmatrix}\binom{dp}{dR}.
\]
The determinant is $i(3HT+3KR-1-s^2)=iRK$. Inverting and using
$d\tau=T\,dp$, $ds=K\,dp$ and $df=-s\,dp$ gives
\begin{equation}\label{system}
               dY=M(Y)\,dZ+N(Y)\,dG
\end{equation}
with holomorphic vector functions $M,N$. The nonvanishing determinant
is what lets us solve for the two boundary differentials.

\section{An initial value on the diameter}
Choose a small Jordan subdomain on the Poisson side sharing a
subarc about the point in question, joining the rest smoothly so
its boundary is $C^{1,\beta}$. By the Kellogg--Warschawski theorem
\cite[Chapter 3]{P} a conformal parametrization $Z_0$ from the upper
half-plane extends with continuous nonzero derivative on a small
real interval about zero mapping to this arc. We center at the
chosen point. Then $G_0=G\circ Z_0$ is holomorphic above the
interval and Lipschitz up to it, with bounded derivative inside.
On the interval the parameter $p(t)$ is $C^1$ with nonzero
derivative by regularity of $Z$. The given $Y(t)$ satisfies
\eqref{system} with drivers $Z_0,G_0$ there.

For completeness neither driver needs an extension through the
diameter at this stage. On a closed upper half-disk of radius $r$
consider continuous vector functions $V$, holomorphic inside and
taking values in a fixed small closed ball about $Y(0)$. Map $V$ to
\[
 Y(0)+\int_0^\zeta
      \big(M(V)Z_0'+N(V)G_0'\big)\,dw .
\]
The integral denotes the holomorphic primitive normalized by
continuity at zero. Bounded integrands on the convex half-disk give
Lipschitz primitives. The displacement is bounded by $Cr$ and
the difference of two images by $C'r$ times the uniform distance
of the arguments. The constants are independent of small $r$
because $M,N$ are Lipschitz on the ball. For small $r$ this defines
a contraction of a complete space into itself.

The fixed point has the required real trace. Indeed integrate on
horizontal segments at height $\epsilon$ and pass to the diameter
on each shorter interval. The coefficients converge uniformly.
The drivers converge uniformly with uniformly bounded variations,
so their integrals against continuous coefficients converge, first
by integration by parts for piecewise linear coefficients and then
by uniform approximation. The trace therefore solves the same
integral equation as $Y(t)$ with the same initial value. Uniqueness
follows by the integral Gronwall inequality since the drivers are
Lipschitz. Every component now has real boundary values. Schwarz
reflection extends the components holomorphically through the
diameter. Since $p'(t)\ne0$, analytic inversion gives the result
in the original parameter. \hfill$\square$

\section*{Verification and provenance}
\begingroup\small
Lean checks the moment elimination, signs and complex determinant in real coordinates. Python uses exact rational arithmetic and includes a degenerate example. The input regularity and the analytic continuation argument are not formalized.

This article revises part of an \href{https://github.com/jiaruiz077-cloud/F06-math-/blob/a6778b69da1f477ab410123d702851d3b148f510/01-\%E6\%96\%B9\%E5\%BD\%A2\%E5\%9E\%84\%E6\%96\%AD\%E7\%AD\%9B\%E9\%80\%89\%E9\%97\%AE\%E9\%A2\%98\%E7\%9A\%84\%E5\%85\%A8\%E5\%B1\%80\%E6\%AD\%A3\%E5\%88\%99\%E6\%80\%A7\%E4\%B8\%8E\%E8\%A7\%A3\%E6\%9E\%90\%E8\%87\%AA\%E7\%94\%B1\%E8\%BE\%B9\%E7\%95\%8C.pdf}{earlier public preprint}. Generative AI contributed substantially to the mathematical arguments and writing. OpenAI Codex assisted with literature comparisons, revision, Lean proofs and finite checks. No external peer review is claimed.\par\endgroup


\begin{thebibliography}{MRZ}\small
\bibitem[MRZ]{MRZ} R. J. McCann, C. Rankin and K. S. Zhang, \href{https://arxiv.org/abs/2412.15505v4}{The monopolist's free boundary problem in the plane}.
\bibitem[CFZ]{CFZ} S. Chen, A. Figalli and Y. R. Zhang, \href{https://arxiv.org/abs/2603.21196}{Global regularity and free boundary geometry in the planar Choné--Rochet model}.
\bibitem[MOR]{MOR} R. J. McCann, L. D. O'Brien and C. Rankin, \href{https://arxiv.org/abs/2603.14100}{On the Hausdorff dimension and singularities of the monopolist's free boundary curve}.
\bibitem[P]{P} C. Pommerenke, \emph{Boundary Behaviour of Conformal Maps}, Springer, 1992.
\end{thebibliography}
\end{document}